\documentclass[11pt]{article}
\usepackage{amsmath,amssymb}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}\newtheorem{corollary}[theorem]{Corollary}
\newenvironment{proof}{\par\smallskip\noindent\textit{Proof.} }{\hfill$\square$\par\smallskip}
\title{Uniform prime-pair bounds along cubic orbits and rigidity of reflected products}
\author{Hugejile Liang}\date{}
\begin{document}\maketitle
\begin{abstract}
For $f(T)=25920T^3-3T$ we bound simultaneous prime values of neighbouring integers along an orbit, uniformly for each observation time common to all initial values. For $r$ consecutive tests of five pairs the bound is $O_r(X/(\log X)^{8r+2})$ among $X$ initial values. The proof truncates inverse images locally, using effective Chebotarev in extensions of slowly growing degree. For fixed positive upper frequency of output success, the exceptional set is $O_\delta(X\exp(-c_\delta\sqrt{\log X}))$. We classify single primes for the five pairs and pairs of primes for the output that force a divisibility obstruction at every sufficiently late time. A separate $2$-adic argument rules out higher odd Chebyshev polynomials as maximal-degree completions of the underlying product identity with fixed proportional inputs.
\end{abstract}
{\small\noindent\textit{2010 Mathematics Subject Classification.} 11G32, 11N36, 37P05.\par
\noindent\textit{Keywords.} Chebyshev polynomials, orbit sieve, finite fields, Chebotarev theorem.\par
\noindent\textit{Short title.} Prime pairs along cubic orbits.\par}
\section{The recurrence and the counting problem}
Put $A=\{90,120,180,360\}$, $f(T)=25920T^3-3T$, $t_0=t\ge1$ integral and $t_{j+1}=f(t_j)$. Write $f^j$ for iteration. For signed inputs $(-360,180,120,-90)t$ the solution of
\begin{equation}\label{identity}
(z+1)\prod_i(x_i+1)-(z-1)\prod_i(x_i-1)=2
\end{equation}
is $z=180f(t)$, by expansion. At time $j$ the full test requires primality of all ten neighbours of the five centres $a t_j$ ($a\in A$) and $180t_{j+1}$. The output test uses just $180t_{j+1}\pm1$. The initial time is zero. We count initial values, with the observation time common to all of them.

\begin{theorem}\label{main}
Let $B$ be a fixed nonempty finite set of distinct pairs $(i,a)$ with $i\ge0$ integral and $a\in A$. Put $m=|B|$. Uniformly for integers $j\ge0$ and $X\ge3$,
\[
\#\{1\le t\le X:\ a f^{j+i}(t)\pm1\text{ both prime for all }(i,a)\in B\}
\ll_B X(\log X)^{-2m}.
\]
For $r\ge1$ consecutive full tests take $B=(\{0,\ldots,r-1\}\times A)\cup\{(r,180)\}$. For $r$ consecutive output tests take $B=\{1,\ldots,r\}\times\{180\}$. The exponents are $8r+2$ and $2r$, respectively.
\end{theorem}
The bounds for fixed tests and growing windows also apply to $\lambda T^3-3T$ for integers $\lambda\ge5$ when the target cubics are irreducible with nonsquare discriminant, as detailed after Theorem~\ref{grow}. The final section explains a restriction on extending the reflected product construction to higher odd degrees.

The uniformity matters because the degrees grow like $3^j$. The theorem gives no lower bound. The finite-field and division-field background includes Gassert \cite{G} and Jones--Rouse \cite{JR}. We give details of the local truncation and the dependence on the field degree.

\section{Counting inverse images uniformly}
Fix $c=\pm1/a$ and put $h=72\sqrt5$, $u+u^{-1}=hc$. Thus $h^2=25920$ and
\[
hf(T)=(hT)^3-3hT,\qquad (v+v^{-1})^3-3(v+v^{-1})=v^3+v^{-3}.
\]
Exclude the finitely many primes dividing $2\cdot3\cdot5\prod_{a\in A}(25920-4a^2)$. Write $R_s(p)$ for the number of roots of $f^s(T)=c$ in $\mathbb F_p$.
\begin{lemma}\label{stable}
If $p\not\equiv\pm1\pmod {3^{k+1}}$, then $R_s(p)=R_{\min(s,k)}(p)$ for every $s\ge0$.
\end{lemma}
\begin{proof}
Work in an algebraic closure of $\mathbb F_p$. We have $h^p=\psi h$ and $u^p=\psi u^\epsilon$ for signs $\psi,\epsilon$, since $u\ne u^{-1}$. Each root is uniquely $(v+v^{-1})/h$ with $v^{3^s}=u$. Indeed inversion exchanges the two possible choices of $u$. The root is rational over $\mathbb F_p$ exactly when $v^p=\psi v^\epsilon$, as is seen by raising to $3^s$. Thus we count solutions of
\[
v^{3^s}=u,\qquad v^{p-\epsilon}=\psi.
\]
For $g=\gcd(3^s,p-\epsilon)$ there are $g$ solutions if $u^{(p-\epsilon)/g}=\psi^{3^s/g}=\psi$, and zero otherwise, by B\'ezout's identity. Both the test and the count stabilize at $s=\nu_3(p-\epsilon)\le k$.
\end{proof}

\begin{lemma}\label{average}
For $0\le l\le k$, there is a Galois field $L/\mathbb Q$ of degree $n\ll 3^{2k}$, ramified only at the fixed excluded primes, on which the Frobenius statistic
\[
{\bf1}_{p\not\equiv\pm1\ (\mathrm{mod}\ 3^{k+1})}R_l(p)
\]
is a class function with group mean $1-3^{-k}$. Its absolute discriminant satisfies $\log D_L\ll n\log(2n)$.
\end{lemma}
\begin{proof}
Set $E=\mathbb Q(h,\sqrt{h^2c^2-4},\zeta_{3^{k+1}})$, an abelian extension, and $L=E(w)$ with $w^{3^l}=u$. The cubic $f(T)-c$ is irreducible over $\mathbb Q$. Modulo 107 the number of solutions of $af(T)=1$ is zero for each of the four $a$ (loop over $T=0,\ldots,106$), and oddness treats the other sign. Its discriminant $27\cdot25920(4-25920/a^2)$ has square class $3,33,3,57$, respectively. Hence the field generated by any root is a nonnormal cubic and cannot lie in $E$. If $u$ were a cube in $E$, the cubic would have a root there.

Since $E$ contains the relevant roots of unity, $\mathrm{Gal}(L/E)$ embeds by $w\mapsto\xi w$ into the cyclic group of order $3^l$. A proper subgroup for $l>0$ would fix $w^{3^{l-1}}$, contradicting the preceding paragraph. Moreover all rational conjugates of $u$ are among $\pm u^{\pm1}$, so $L$ is Galois over $\mathbb Q$. The kernel acts transitively on the $3^l$ distinct roots $(\xi w+(\xi w)^{-1})/h$. In each coset of the kernel the mean number of fixed roots is one, by counting separately the elements fixing each root. Restriction to the cyclotomic field is surjective and two of its $2\cdot3^k$ automorphisms are omitted. This gives the stated mean. Reduction preserves the parametrization and distinctness at all retained primes, so Frobenius fixed points count the roots there.

The degree follows from the construction. Away from the excluded primes $u$ is a unit by its quadratic equation, so adjoining its $3^l$-th roots causes no further ramification there. For completeness, at a ramified rational prime $q$ with index $e$ the different exponent locally is at most $e-1+e\nu_q(e)$. Over the maximal unramified subfield use an Eisenstein generator and its derivative. The leading term has this valuation and nonzero terms have distinct valuations modulo $e$. Summing with residue degrees gives $\nu_q(D_L)\le n(1+\log_q n)$, as required.
\end{proof}
\section{A uniform upper bound}
\begin{proof} We prove Theorem \ref{main}.
For distinct signed targets at offsets $i\le i'$ a collision requires $f^{i'-i}(c)=c'$ modulo $p$. These equalities fail over $\mathbb Q$. For positive offset difference this follows from $\nu_5(c)=-1$ and $\nu_5(f(x))=1+3\nu_5(x)$ whenever $\nu_5(x)<0$. At equal offsets the targets differ. Discard the finitely many primes of collision, independently of $j$.

On a dyadic block $Y<p\le2Y$, $Y=2^b$ sufficiently large, set $k=\lfloor\log_3((\log Y)^{1/20})\rfloor$. Discard $p\equiv\pm1\pmod{3^{k+1}}$ on this block. For the remaining primes let $\omega_j(p)$ count the union of all forbidden classes $f^{j+i}(t)=\pm1/a$ modulo $p$. Give discarded primes weight zero. By Lemma \ref{stable} the count for each signed target is obtained with $l=\min(j+i,k)$. Only the counts are truncated. For example in Lemma~\ref{stable} take $p=7$, $k=1$, $c=1/180$. At depths one and two the root sets are $\{1\}$ and $\{4\}$ respectively, with the same size. The classes used to sieve are the actual ones at depth $j+i$.

The observation time is common to the starting values under consideration. A bound uniform in this time cannot be summed over infinitely many choices of time.

\paragraph{Uniformity in the field degree.} Here are details justifying uniform use of effective Chebotarev. By Lemma \ref{average}, $n\ll(\log Y)^{1/10}$ and $\log D_L\ll n\log(2n)$. In fact $D_L^{1/n}\ll n$, since each ramification index divides $n$ and the product of $q^{\nu_q(n)}$ over the fixed ramified primes is at most $n$. Thus $10n(\log D_L)^2=o(\log Y)$. By \cite[Theorems 1.3 and 1.4, (1.6)--(1.8)]{LO}, the error for a conjugacy class at $Y\le x\le2Y$ is bounded by
\[
O\big(x\exp(-c_1\sqrt{\log x/n})\big)+\operatorname{Li}(x^{\beta_0}),
\]
with the last term only for a possible exceptional zero. Since $L/\mathbb Q$ is normal, the normal-extension estimate gives, for $D_L>1$,
\[
1-\beta_0\ge\min\{(4\log D_L)^{-1},(cD_L^{1/n})^{-1}\}.
\]
The root discriminant estimate above thus gives $1-\beta_0\gg 1/(n\log(2n))$. In particular $(1-\beta_0)\log Y\gg (\log Y)^{9/10}/\log\log Y$. The estimate is uniform in the observation time because the truncated depth is at most $k$. Even after multiplying by $n$ classes and a maximum weight $3^k$ the error is $O(Y/(\log Y)^3)$. Summing the $2m$ separate estimates gives, uniformly in $j$,
\[
\sum_{Y<p\le x}\omega_j(p)=2m(1-3^{-k})\int_Y^x\frac{du}{\log u}+O_B(Y/(\log Y)^3).
\]
There is no independence assumption on different targets. Partial summation on each block and $\sum_b b^{-1-1/20}<\infty$ now yield
\begin{equation}\label{sums}
\sum_{p\le y}\frac{\omega_j(p)}p=2m\log\log y+O_B(1),\qquad
\sum_{p\le y}\frac{\omega_j(p)\log p}p\ll_B\log y .
\end{equation}

Take $Q=\sqrt X$. For $t\ge Q$ all neighbours exceed $Q$, so primality implies avoidance at primes $p\le Q$. Write $S$ for the surviving starts in $[Q,X]$, $N=|S|$, and $H(\alpha)=\sum_{t\in S}\exp(2\pi i t\alpha)$. Suppress $j$ in $\omega$. For squarefree $q\le Q$ put $g(q)=\prod_{p\mid q}\omega(p)/(p-\omega(p))$. The zero residue is always allowed. We have
\[
N^2g(q)\le\sum_{b\bmod q,\ (b,q)=1}|H(b/q)|^2.
\]
Indeed for each $p\mid q$ with $\omega(p)>0$ take a function equal to $1$ on allowed residues and $-(p-\omega(p))/\omega(p)$ elsewhere. The product modulo $q$ has Fourier support on reduced fractions, normalized squared norm $1/g(q)$ and sum $N$ over $S$. Apply Cauchy--Schwarz. The zero-weight case is trivial. The fractions for all such $q$ are separated on the circle by $1/Q^2$. On disjoint arcs of length $1/(2X)$ around them, compare $|H|^2$ at the centre to its average plus the integral of its absolute derivative. Summing gives at most $2X\int|H|^2+2\int|HH'|\ll XN$ by Parseval.

Finally, put $y=X^\eta$ for a sufficiently small constant $\eta>0$ depending only on $B$. The total weight over squarefree products of primes up to $y$ is $\prod_{p\le y}(1-\omega(p)/p)^{-1}\gg_B (\log X)^{2m}$ by \eqref{sums}. The mean of $\log q$ in this distribution is $\sum_{p\le y}\omega(p)\log p/p\le(\log X)/4$ for large $X$. At least half the weight lies below or at $Q$. Dividing the large sieve bound by this weight and adding the $O(\sqrt X)$ smaller starts proves the result.
\end{proof}

\begin{corollary}
Let $d_B(t)$ be the upper asymptotic frequency in $j$ of the tests in Theorem \ref{main} all succeeding. Then $\sum_{t\le X} d_B(t)\ll_B X/(\log X)^{2m}$. In particular at most $O_B(X/(\delta(\log X)^{2m}))$ starts have $d_B(t)\ge\delta>0$.
\end{corollary}
\begin{proof}
For each fixed $X$, survival under the retained primes $p\le Q$ is eventually periodic in $j$ for each start, by the finite state space. Its time average exists and majorizes $d_B(t)$ for $t\ge Q$. Average the uniform bound on $N$ over time, interchange the finite sum and the limit, and add the smaller starts.
\end{proof}
The corollary allows infinitely many successes at a fixed start, even with zero frequency. Also, the theorem does not count the union over arbitrary observation times chosen separately for each start.

\subsection{Growing windows and a stronger exceptional-set bound}
\begin{theorem}\label{grow}
Fix $0<\delta\le1$. There exist $c_\delta,\gamma_\delta>0$ such that for $H=\lfloor\gamma_\delta\sqrt{\log X}\rfloor$ and all sufficiently large $X$, uniformly in $j\ge0$,
\[
\#\{t\le X:\text{at least }\delta H\text{ outputs succeed at times }j,\dots,j+H-1\}
\ll_\delta X\exp(-c_\delta\sqrt{\log X}).
\]
The same bound, with possibly different constants, holds for the number of starts of output upper frequency at least $\delta$ and hence also for full upper frequency at least $\delta$.
\end{theorem}
\begin{proof}
Use only the slope $180$. For offset $0\le i<H$ the output at time $j+i$ uses depth $s=j+i+1$. For each signed target $c=\pm1/180$ let $W_{s,c}(p)$ be its depth-$s$ root count with the dyadic omissions of Section 3 but before removing collisions. The separate Chebotarev estimates above give, with an absolute $C$ and uniformly in $s$,
\[
\sum_{U<p\le V}\frac{W_{s,c}(p)}p=\log\frac{\log V}{\log U}+o_{U\to\infty}(1),\qquad
\sum_{p\le V}\frac{W_{s,c}(p)\log p}{p}\le C\log V .
\]
The first error is uniform for $V\ge U$ because the partial summation errors over all dyadic blocks from $U$ onwards have a convergent majorant. In particular the loss from $3^{-k}$ on the blocks is $O((\log U)^{-1/20})$.

Discard every prime dividing the numerator of $f^d(c)-c'$ for the two possible signs of $c,c'$ and $1\le d\le H$. These numerators are nonzero. If $x=r/s$ in lowest terms has height $h(x)=\log\max(|r|,|s|)$ then $h(f(x))\le3h(x)+\log25923$. The logarithm of the product of the absolute numerators is therefore $O(3^H)$. There are $O(3^H)$ discarded primes. Since $W_{s,c}(p)\le(\log p)^{1/20}$ on retained blocks, the loss per signed target above $U=\exp(2H)$ is $O(3^H(2H)^{1/20}e^{-2H})=o(1)$. Distinct signs at the same depth cannot collide at these primes.

Take $V=\exp(bH)$ with $b=2\exp(3/\delta)$. Choose any $m=\lceil\delta H\rceil$ offsets in the window and both signs at each. For the resulting union of forbidden classes after the omissions, supported on $U<p\le V$, we have for large $H$
\[
\sum_p\omega(p)/p\ge 2m(3/\delta-o(1))\ge 5H,\qquad
\sum_p\omega(p)\log p/p\le 2CbH^2 .
\]
Choose $\gamma_\delta$ small enough that $2Cb\gamma_\delta^2\le1/4$. Then $V<\sqrt X$ for large $X$. The same large sieve and mean-logarithm argument gives $O(Xe^{-5H})$ starts in $[\sqrt X,X]$ for the chosen subset. There are at most $2^H$ subsets. Including small starts yields $O(Xe^{-4H}+\sqrt X)$.

For the assertion about upper frequency, apply the window argument with threshold $\delta/2$. The retained primes depend on the fixed scale and window length and are the same for all starting times. Count windows using only avoidance at the retained primes, which is eventually periodic for every start at fixed $X$. For a start at least $\sqrt X$ with upper frequency at least $\delta$, the limiting average number of surviving offsets per window is at least $\delta H$. Thus a fraction at least $\delta/2$ of windows have at least $\delta H/2$ surviving offsets. Averaging the bound just proved for these sieved windows and adding small starts proves the claim.
\end{proof}
\paragraph{A wider family.}
Theorems \ref{main} and \ref{grow} hold with $f(T)=\lambda T^3-3T$ for any fixed integer $\lambda\ge5$ and any fixed finite set of integer slopes $a\ge2$ for which $f(T)-1/a$ is irreducible with nonsquare discriminant over $\mathbb Q$. In Theorem \ref{grow} choose any one of these slopes for the output. The constants may depend on the fixed data. Indeed replace $h$ by $\sqrt\lambda$ and omit primes dividing $6\lambda\prod_a a(\lambda-4a^2)$. The proof of Lemma \ref{average} uses the cubic hypotheses exactly to exclude a cube in an abelian field. Every positive-depth equality $f^d(c)=c'$ between signed targets would give a rational root $f^{d-1}(c)$ of $f(T)-c'$, impossible by irreducibility and oddness. The height inequality now uses $\log(\lambda+3)$. The orbit still grows on positive integers, so the size argument for the sieve is unchanged. This gives infinitely many examples even with the original four slopes, by taking positive $\lambda\equiv25920\pmod {107}$ with $\lambda>4\cdot360^2$. The cubic tests modulo 107 persist and the discriminants are negative.

\section{Exact periodic obstructions}
Say that a prime hits if it divides at least one tested neighbour. A finite set covers a start if at every sufficiently late time at least one member hits. All the primes in the next two classifications are below the smallest neighbour, $89$, so a hit forces compositeness even at time zero.
\begin{theorem}\label{one}
For the full test the complete list of singleton covers is
\[
\begin{array}{c|l}
p&t\bmod p\\\hline
7&\pm1,\pm3\\11&\pm1,\pm5\\17&\pm2,\pm5,\pm6,\pm7\\19&\text{all nonzero residues}\\41&\pm15,\pm18
\end{array}
\]
For $19$ hits occur at all $j\ge2$, and for the others at all $j\ge0$. The fraction of starts escaping the list is $6993/1019711$, also within the even integers.
\end{theorem}
\begin{proof}
The primes $2,3,5$ never hit. On the eventual cycle modulo $p$ there must be an input hit $x=\pm1/a$, since any output hit is an input hit one step later. The next step must also hit. Thus $p$ divides a numerator of
\[
bf(1/a)\pm1\quad(a,b\in A),\qquad 180 f^2(1/a)\pm1\quad(a\in A).
\]
None vanishes by the $5$-adic calculation above. Trial division gives, after removal of $2,3,5$,
\[
7,11,13,17,19,23,29,31,37,41,79,83,157,271,313.
\]
For reproducibility the entire remaining enumeration is as follows. For each listed $p$ and $x=0,\dots,p-1$, start an empty list. Append $x$ and replace it by $f(x)\bmod p$ until $x$ is already in the list. Keep the starting residue precisely if all entries $y$ from the first occurrence of this repeated state to the end satisfy
\[
(180 f(y))^2=1\quad\text{or}\quad (ay)^2=1\text{ for some }a\in A\pmod p.
\]
The retained residues are tabulated above. Testing the preceding entries gives the stated delays. In particular $f(x)\equiv4x^3-3x\pmod{19}$. Up to sign, $1,\ldots,9$ map to $1,7,4,3,9,9,2,9,1$. After two steps only $1,2,3,4,7$ occur, hit by $360,180,120,90$ and the output respectively. The Chinese remainder theorem gives the fraction $3\cdot7\cdot9\cdot1\cdot37/(7\cdot11\cdot17\cdot19\cdot41)$, independently of parity.
\end{proof}
For $t=5450829769$ the orbit modulo 19 starts $6,10,18,18,\ldots$. Thus $19\mid360t_j-1$ from time two, and $31\mid90t_1+1$ already at time one.

\begin{theorem}\label{two}
No singleton covers the output test. Two distinct primes cover exactly when they are drawn from the following table with starting residues in opposite columns. The hit times then have the indicated parity from time zero.
\[
\begin{array}{c|cc}
p&\text{even times}&\text{odd times}\\\hline
7&\pm1&\pm3\\19&\pm7&\pm2\\41&\pm15&\pm18
\end{array}
\]
The union has density $488/5453$.
\end{theorem}
\begin{proof}
Identify $x$ with $-x$ modulo $p$, which is possible by oddness. On the eventual cycle in this quotient there is at most one state mapping to $[1/180]$. Therefore the nonempty eventual hit times form one residue class modulo the cycle length $L$. Length one would require $180 f(1/180)=-11/5\equiv\pm1$, impossible for $p\ge7$. Two classes can cover only when both have density $1/2$ and opposite phases. Length two requires
\[
180 f^2(1/180)=-1199/625\equiv\pm1\pmod p.
\]
Since $574=2\cdot7\cdot41$ and $1824=2^5\cdot3\cdot19$, only the displayed primes remain. Iterating each residue to repetition and testing $(180 f(x))^2=1$ gives the table, including any transient. Each pair gives eight classes modulo its product. Over modulus $7\cdot19\cdot41$ the sum is $8(41+19+7)$ and each of the three pairwise overlaps has $16$ classes, with no triple overlap. For example $t=36$ gives hits by 7 at even times and 19 at odd times.
\end{proof}

\begin{theorem}
For either test and every fixed $h$, only finitely many inclusion-minimal covering sets of $h$ primes can occur as the start varies. They are effectively enumerable.
\end{theorem}
\begin{proof}
Sort the quotient cycle lengths $L_1\le\cdots\le L_h$. Each cycle has at most $b=5$ marked states for the full test and $b=1$ for the output test. By minimality the first $k<h$ primes miss at least one class modulo $D_k=\mathrm{lcm}(L_1,\ldots,L_k)$, with $D_0=1$. Hence $1/D_k\le b(h-k)/L_{k+1}$, bounding the lengths recursively. Each contributing cycle contains $[1/a]$ for some $a\in A$. Thus its prime divides the nonzero numerator of $af^{L_i}(1/a)\pm1$. Factoring the finite list and testing residues completes the algorithm. The bound can be extremely large.
\end{proof}
No fixed finite prime list covers every start. A multiple of its product remains zero modulo each prime forever. This observation leaves open covers of unbounded size and failures involving varying primes.
\section{Rigidity of the multiple-angle construction}
Define $D_0=2$, $D_1=X$, $D_j=XD_{j-1}-sD_{j-2}$. Then $D_j(u+s/u,s)=u^j+(s/u)^j$ and $D_j(2\cos\theta,1)=2\cos(j\theta)$.
\begin{theorem}\label{rigid}
Let $n=d+1$ be even, $d\ge5$, and $x_i=v_i t$ with fixed nonzero signed integers $v_i$. If \eqref{identity} determines a polynomial $z(t)$ of degree $d$, then $z(t)$ cannot be $\alpha D_d(\beta t,1)$ for any nonzero constants $\alpha,\beta$ over $\mathbb C$.
\end{theorem}
\begin{proof}
Write $e_j$ for the elementary symmetric functions of the $v_i$. Expansion gives $z\sum_{j\text{ odd}} e_j t^j=-\sum_{j>0\text{ even}} e_j t^j$. The numerator has degree $n$, so the multiplier of $z$ is $e_1t\ne0$ as a polynomial. Set $M=\mathrm{lcm}_i|v_i|$, $w_i=M/v_i$, $Y=Mt$, and write $E_j$ for the elementary symmetric functions of the $w_i$. The $w_i$ have gcd one. Complementing subsets gives $E_1=E_3=\cdots=E_{n-3}=0$, $E_{n-1}\ne0$ and
\[
z=-\frac{Y^d+E_2Y^{d-2}+\cdots+E_{n-2}Y}{E_{n-1}}.
\]
If the claimed scaling existed, monic normalization would give the numerator $D_d(Y,s)$ with $s=(M/\beta)^2=-E_2/d=\sum_i w_i^2/(2d)$. This is rational with odd denominator. Hence
\[
F(X)=\prod_i(X-w_i)=X D_d(X,s)-E_{n-1}X+E_n.
\]
By Newton's identities $F$ and $XD_d$ have identical power sums up to order $n-2$. The roots of $D_d$ are $2\sqrt{s}\cos((2j+1)\pi/(2d))$, $0\le j<d$. Expanding each even power into exponentials and summing over $j$ leaves only the middle term, so
\begin{equation}\label{mom}
\sum_i w_i^{2k}=d\binom{2k}{k}s^k\qquad(2\le2k\le n-2).
\end{equation}

Reduce rationals with odd denominators modulo powers of two. The number $b$ of odd $w_i$ is positive and even, since the vector is primitive with zero sum. Also $E_{n-1}$ is even, since either two or more entries are even or all $n$ are odd. If $b<n$, then modulo two
\[
X^{n-b}(X+1)^b=XD_d(X,s).
\]
Even $s$ gives $X^n$ on the right, impossible. For odd $s$, choose a primitive $d$-th root $u$ in $\overline{\mathbb F}_2$. Then $u+u^{-1}$ is a root on the right and is neither zero nor one, because $d>3$. This too is impossible.

Thus all $w_i$ are odd. If $s$ is odd then $n\equiv2\pmod4$ by the second moment. For $d\ge7$ the sixth moment has right side $20d s^3\equiv0\pmod4$ whereas its left side is $n\equiv2\pmod4$. For $d=5$ the fourth moment has left side $6\pmod{16}$ and right side $30s^2\equiv14\pmod{16}$.

If $s$ is even then $(X+1)^n=X^n+1$ modulo two, forcing $n=2^r$ with $r\ge3$ by the binary expansion of $n$. Use $k=2^{r-2}$ in \eqref{mom}. An odd square is one modulo eight, and repeated squaring gives $w_i^{2^{r-1}}\equiv1\pmod{2^{r+1}}$. The left side is $2^r$ modulo $2^{r+1}$. The central binomial coefficient has valuation one since $k$ is a power of two, by the factorial valuation formula. For $r\ge4$ the right side has valuation at least $1+2^{r-2}\ge r+1$. When $r=3$, eight odd squares sum to zero modulo eight, so $\nu_2(s)\ge2$ and the right side has valuation at least five. This completes the contradiction.
\end{proof}
The cubic at the beginning realizes the angle identity after scaling. The theorem leaves open nonproportional inputs, variable slopes and lower degrees. It does not rule out higher-degree completions with other coefficients.

\paragraph{Scope and verification.} The accompanying Python script reproduces the finite classifications, checks the root counts at sample primes and tests the degree-five and degree-seven coefficient constraints modulo eight. These checks supplement the arguments. The results concern one construction and give no proof of infinitely many twin primes or of Goldbach's conjecture. Priority has not been established.
\paragraph{Contributions and use of AI.} Hugejile Liang proposed the research problems, the principal claims and the overall research design, and directed the work. OpenAI Codex (GPT-6.3 Astra, accessed through the Codex application, December 2026) assisted in parts of the derivations, in literature and novelty searches, in writing and checking numerical code and examples, and in drafting and revising the text. The text is a mix of human-written and AI-generated material. All arguments, computations and references were checked and verified by the author, who understands every statement in the manuscript and takes full responsibility for its content.
\paragraph{Funding.} This research received no funding.
\paragraph{Competing interests.} The author declares no competing interests.
\paragraph{Data availability.} The mathematical arguments are given in the text. Supporting computational material is supplied separately.


\begin{thebibliography}{99}
\bibitem{G} T. A. Gassert, Chebyshev action on finite fields, arXiv:1209.4396.
\bibitem{JR} R. Jones and J. Rouse, Galois theory of iterated endomorphisms, arXiv:0706.2384.
\bibitem{LO} J. C. Lagarias and A. M. Odlyzko, Effective versions of the Chebotarev density theorem, in \textit{Algebraic Number Fields}, Academic Press, 1977, 409--464. See Theorems 1.3 and 1.4, including the quoted bound of H. M. Stark.
\end{thebibliography}
\end{document}